\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,needspace}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=146mm,textheight=230mm,centering,headsep=6mm,footskip=10mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[The unfair 0--1 conjecture for trinomial factors]{The unfair 0--1 polynomial conjecture\\ for trinomial factors}
\author[Alessandro Baravelli]{Contributed by Alessandro Baravelli}
\hypersetup{pdftitle={The unfair 0-1 polynomial conjecture for trinomial factors},pdfauthor={Alessandro Baravelli (contributor)},pdfsubject={An algebraic proof by reversal}}
\begin{document}

\begin{abstract}
Let $A$ and $B$ be monic polynomials with nonnegative real coefficients.
We prove that if $AB$ is a $0$--$1$ polynomial and $A$ is a trinomial,
then both factors are $0$--$1$ polynomials. In a counterexample we could
take $A=1+ax^r+x^m$ with $0<a<1$. The product of all conjugates of $A$
divides $AB$ in $\mathbb Z[x]$. Reversing this divisor gives a second
$0$--$1$ polynomial. Comparing the two forces the intermediate coefficients
of the minimal polynomial of $-a$ to be all zero or all one. In either
case the norm of $a$ would be a nonzero integer of absolute value less
than one.
\end{abstract}
\maketitle

Suppose $X$ and $Y$ are independent integer-valued random variables with
finite support. If $X+Y$ is uniform on its support, must each summand be
uniform on its own support? Ghidelli~\cite[\S1]{ghidelli} traces this
question to G.~Letac around 1969. We give an affirmative answer when
one summand takes exactly three values.

The equivalent polynomial statement is a case of the unfair 0--1
conjecture~\cite{mo}. Call a polynomial \emph{binary} if its coefficients
belong to $\{0,1\}$.

\begin{theorem}\label{main}
Let $A,B\in\mathbb R[x]$ be monic with nonnegative coefficients.
If $AB$ is binary and $A$ has exactly three nonzero terms, then
$A$ and $B$ are binary.
\end{theorem}

To see the equivalence, translate each support to start at zero and divide
each probability generating polynomial by its leading coefficient. The
result is binary exactly when the distribution is uniform on its support.
By independence the polynomial for $X+Y$ is the product of those for $X$
and $Y$, even after normalization.
Conversely, $A/A(1)$ and $B/B(1)$ give the two distributions.

For exponents $0,r,m$, Ghidelli~\cite[Theorem~1.2]{ghidelli} proved the
case $(r,m)=(2,5)$. Hare's computations~\cite{hare} for factors of
degree at most $15$ include $(3,5)$. For $r=2$, Dvorsky's combined
theorem~\cite[Theorem~1.1]{dvorsky} covers $m\ge7$, using a companion
manuscript~\cite{companion} for odd $7\le m\le339$. Kenjaev~\cite[Theorem~1.2]{kenjaev}
treated $r=3$ with $3\nmid m$.

In a counterexample we may take $A=1+ax^r+x^m$ with $0<a<1$ and
$r<m-r$. Reversing $A$ alone destroys binarity. Reversing the product
of all its conjugates preserves binarity and subtracts the trace of $a$
from the coefficient of $x^r$. We show that every intermediate
coefficient of the minimal polynomial of $-a$ equals this trace.

\section{Reversing a factor}

Remove any initial powers of $x$ from the factors and write $C=AB$.
Since $B$ is monic, each coefficient of $A$ contributes its full value
to some coefficient of $C$ and is therefore at most one. Likewise for $B$.
The constant terms multiply to one, so both are one. Write
\begin{equation}\label{basic}
 A=1+ax^r+x^m,\qquad c_n=b_n+a b_{n-r}+b_{n-m},
\end{equation}
where $0<r<m$ and $b_n,c_n$ denote the coefficients of $B,C$. All
coefficient sequences are extended by zero outside their ranges.

If $a=1$, division of $C$ by the monic integer polynomial $A$ gives
$B\in\mathbb Z[x]$, so $B$ is binary.
Suppose $0<a<1$. Then $c_r=b_r+a=1$, so $b_r=1-a>0$.
This rules out $m=2r$, for then $c_m\ge 1+a b_r>1$.

Write $R^*(x)=x^{\deg R}R(1/x)$ for the reversal of $R$. By reversing
both factors if necessary, take $s=m-r>r$. Reversing $A$ alone moves
$ax^r$ to $ax^s$, leaving the nonintegral coefficient $1-a$ at $x^r$ in $A^*B$.

Reversing an integer factor of $C$, however, preserves binarity
\cite[Lemma~3]{filaseta}. Indeed, write $C=NH$ with $N,H\in\mathbb Z[x]$
and put $J=N^*H$. Then $JJ^*=CC^*$ and $J(1)=C(1)$. Comparing the
coefficients of $x^{\deg C}$ in the first identity gives
\[
 \sum_n j_n^2=\sum_n c_n^2=C(1)=\sum_n j_n,\qquad j_n=[x^n]J.
\]
Thus $\sum_n j_n(j_n-1)=0$. By integrality each term is nonnegative,
so $J$ is binary.

\section{The product of the conjugates}\label{minimal}

The roots of $A$ are algebraic integers since they are roots of $C$.
By Vi\`ete's formulas, so is $a$. Let $a_1=a,\ldots,a_d$ be its conjugates.
The minimal polynomial of $t=-a$ is
\[
 M(z)=\prod_{i=1}^d(z+a_i)\in\mathbb Z[z],
\]
and $d\ge2$ since $-1<t<0$. Put $U=1+x^m$ and $y=U/x^r$. Then
$A=x^r(y-t)$, and the factor we wish to reverse is
\[
 N=\prod_{i=1}^d(U+a_i x^r)=x^{dr}M(y)\in\mathbb Z[x].
\]
We need to show that $N$ divides $C$. The same calculation will also
locate two arithmetic progressions in the support of $C$.

Monic division by $A$ gives $B\in\mathbb Z[t][x]$. Let $L$ extract the
last coordinate in the power basis of $\mathbb Z[t]$,
\[
 L(u_0+u_1t+\cdots+u_{d-1}t^{d-1})=u_{d-1}.
\]
Extend $L$ coefficientwise to Laurent polynomials in $x$, so that factors
in $\mathbb Z[x,x^{-1}]$ pass through $L$. For $f\in\mathbb Z[z]$ of
degree at most $d$, the divided difference
\[
 \frac{f(y)-f(z)}{y-z}
\]
has degree at most $d-1$ in $z$, with coefficient $[z^d]f$ at $z^{d-1}$.
Thus, on setting $z=t$ and using $x^r(y-t)B=C$, we obtain
\begin{equation}\label{projection}
 x^r\bigl(f(y)L(B)-L(f(t)B)\bigr)
 = C\,L\left(\frac{f(y)-f(t)}{y-t}\right)
 = C\,[z^d]f.
\end{equation}

First take $f=M$. Since $M(t)=0$ and $M$ is monic, multiplication
by $x^{(d-1)r}$ gives
\[
 N L(B)=x^{(d-1)r}C.
\]
Since $N(0)=1$, $N$ is coprime to $x$ and hence divides $C$ in $\mathbb Z[x]$.
Writing $C=NH$, we have $L(B)=x^{(d-1)r}H$ and $H(0)=1$.

Now take $f(z)=z^{d-1-h}$ for $0\le h<d$. The right side
of \eqref{projection} vanishes, so
\[
 L(t^{d-1-h}B)=y^{d-1-h}L(B)=x^{hr}U^{d-1-h}H.
\]
Since $U(0)=H(0)=1$, the coefficient of $x^{hr}$ gives $L(t^{d-1-h}b_{hr})=1$.
Hence $b_{hr}>0$ by nonnegativity. Its contributions at $hr$, $(h+1)r$
and $m+hr$ in \eqref{basic} force
\begin{equation}\label{ones}
 c_{hr}=1\quad(0\le h\le d),\qquad
 c_{m+hr}=1\quad(0\le h<d).
\end{equation}

\Needspace{10\baselineskip}
To compare $C$ with $J=N^*H$, write
\[
 G(z)=z^d M(1/z)=\prod_{i=1}^d(1+a_i z).
\]
Since $(U+a_i x^r)^*=U+a_i x^s$, Section~1 gives two binary polynomials
\begin{equation}\label{reverse}
 C=U^dH\,G(x^r/U),\qquad J=U^dH\,G(x^s/U).
\end{equation}
Since $r<s$ and $H(0)=1$, the coefficients at $r$
differ by the trace of $a$,
\[
 \eps:=1-j_r=c_r-j_r=[z]G=\sum_i a_i\in\{0,1\}.
\]

It suffices to show that $[z^h]G=\eps$ for every $1\le h<d$.
Indeed, writing $q=\prod_i a_i\in\mathbb Z$ for the norm of $a$, we would have
\[
 M(z)=z^d G(1/z)=z^d+\eps(z^{d-1}+\cdots+z)+q.
\]
Evaluating at $-a$ gives $-q=(-a)^d+\eps\sum_{i=1}^{d-1}(-a)^i$.
For $\eps=0$ this is a single power of $-a$. For $\eps=1$ it is an
alternating sum beginning with $-a$, with terms strictly decreasing in
absolute value. In either case $0<|q|\le a<1$, impossible for an integer.

Since $\eps$ is zero or one, the desired equalities say that $G$ agrees
with the geometric series $1/(1-\eps z)$ through degree $d-1$.
Taking reciprocals, we are left to prove
\begin{equation}\label{target}
 F(z)\equiv1-\eps z\pmod{z^d},\qquad F=1/G.
\end{equation}

\section{A coefficient rigidity lemma}\label{compare}

By \eqref{reverse}, $C F(x^r/U)=J F(x^s/U)=U^dH$.
We shall use the progressions \eqref{ones} together with the bounds
\begin{equation}\label{support}
 c_s=0,\qquad c_{n-r}\le c_n+c_{n-m}\qquad(n\in\mathbb Z).
\end{equation}
Indeed, $c_m=b_m+a b_s+b_0\le1$ and $b_0=1$ force $b_s=0$.
Thus $c_s=a b_{s-r}<1$.
If $c_{n-r}=1$, then $b_{n-r}+b_{n-r-m}=1-a b_{n-2r}>0$,
so at least one of $c_n,c_{n-m}$ is positive. Below $m$ the inequality reads
$c_{n-r}\le c_n$. Starting at $s=m-r$ gives $c_{m-\ell r}=0$ for every $\ell\ge1$.

The following lemma now gives \eqref{target} and completes the proof of
Theorem~\ref{main}.

\begin{lemma}\label{rigidity}
For integers $0<r<s$ and $d\ge2$, put $m=r+s$ and $U=1+x^m$.
Let $C,J$ be binary polynomials with $C$ satisfying \eqref{ones}
and \eqref{support}. Suppose $F\in\mathbb R[[z]]$ satisfies
\[
 F(0)=1,\qquad C F(x^r/U)=J F(x^s/U).
\]
Then $F(z)\equiv1-\eps z\pmod{z^d}$, where $\eps=1-j_r$.
\end{lemma}

\begin{proof}
Suppose the congruence fails. Write
\[
 F(z)=1-\eps z-\sum_{i\ge k}\lambda_i z^i,\qquad
 1\le k<d,\quad \lambda_k\ne0.
\]
Multiply the given identity by $U^\eps$ to clear the denominator of
the linear term. The contributions of $1-\eps z$ become
\[
 \widetilde C=(U-x^r)^\eps C,\qquad \widetilde J=(U-x^s)^\eps J.
\]
Subtracting gives
\begin{equation}\label{diff}
 D:=\widetilde J-\widetilde C
 =\sum_{i\ge k}\lambda_i U^{\eps-i}\bigl(x^{is}J-x^{ir}C\bigr).
\end{equation}

\Needspace{7\baselineskip}
Write $D_n=[x^n]D$. The coefficients of the two adjusted products are
\[
 \tilde c_n=c_n+\eps(c_{n-m}-c_{n-r}),\qquad
 \tilde j_n=j_n+\eps(j_{n-m}-j_{n-s}).
\]
Thus $D_r=j_r-(1-\eps)=0$. But $D$ starts at $u=kr$ with
$D_u=-\lambda_k$ since $r<s$ and $c_0=1$. In particular $k\ge2$
and $\lambda_k$ is an integer. Also \eqref{support} gives
$\tilde j_n=\tilde c_n\ge0$ for $n<u$.

The term $\lambda_k$ contributes again at $u+m$, with a factor
$k-\eps$ from $[x^m]U^{\eps-k}=\eps-k$. To use this factor we must
determine the sign of $\lambda_k$ and eliminate the later coefficients.

The identity $u+m=(k+1)r+s$ suggests pairing the degrees $hr$ and
$hr+s$. This puts $u$ and $u+m$ in consecutive columns.

\Needspace{8\baselineskip}
\medskip
\noindent\emph{The two columns.}
For $h\ge1$, only indices $i\le h$ in \eqref{diff} contribute to column $h$.
Indeed, if $i>h$, both $ir$ and $is$ exceed $hr$. At $hr+s$ the $J$ term
still vanishes since $is>hr+s$, and the remaining exponent on the $C$ side is
\[
 hr+s-ir=m-(i-h+1)r<m.
\]
Only the constant term of $U^{\eps-i}$ can contribute, and the coefficient
of $C$ at this index vanishes by \eqref{support}. Thus only $\lambda_k$
and $\lambda_{k+1}$ can occur in the following columns.
\[
 \begin{array}{c|ccc}
 & h<k & h=k & h=k+1\\ \hline
 D_{hr} & 0 & D_u & D_{u+r}\\
 D_{hr+s} & 0 & D_{u+s} & D_{u+m}
 \end{array}
\]
For $2\le h\le k+1$ all three coefficients of $C$ in $\tilde c_{hr+s}$
equal one by \eqref{ones}, since $hr+s=(h-1)r+m$. Thus $\tilde c_{hr+s}=1$ and
\begin{equation}\label{lower}
 D_{hr+s}=j_{hr+s}-1+\eps(j_{(h-1)r}-j_{hr})
 \le\eps(j_{(h-1)r}-j_{hr}).
\end{equation}

For columns $k$ and $k+1$, write $v=u+s-ks$ and $w=u+r-ks$ for the
indices of $J$ that occur off the diagonal. We obtain
\begin{equation}\label{four}
 \begin{pmatrix}D_u&D_{u+r}\\ D_{u+s}&D_{u+m}\end{pmatrix}
 =
 \lambda_k\begin{pmatrix}-1&j_w-1\\
 j_v&k-1-\eps+j_{w+s}\end{pmatrix}
 +\lambda_{k+1}\begin{pmatrix}0&-1\\0&j_w\end{pmatrix}.
\end{equation}
For $p=0,r,s,m$, the $J$ term in the first matrix gives $j_{u+p-ks}$
since $u+p-ks<m$. The $C$ term gives $c_0=1$, $c_r=1$, $c_s=0$ and
\[
 [x^m]U^{\eps-k}C=c_m+(\eps-k)c_0=1+\eps-k.
\]
Subtracting the last value from $j_{u+m-ks}=j_{w+s}$ gives the lower right
entry. For $\lambda_{k+1}$ only column $k+1$ contributes, with entries
$-c_0=-1$ and $j_{u+m-(k+1)s}-c_s=j_w$.

\medskip
\noindent\emph{The sign of $\lambda_k$.}
We claim that
\begin{equation}\label{sign}
 j_u=0,\qquad \lambda_k\ge1,\qquad k>1+\eps.
\end{equation}
For $\eps=0$ this follows from $j_u-1=-\lambda_k\ne0$.

Suppose $\eps=1$. The columns before $k$ are zero, so \eqref{lower} gives
$j_{hr}\le j_{(h-1)r}$ for $2\le h<k$. Since $j_r=0$, this proves
$j_{hr}=0$ for $1\le h<k$.

These zeros propagate backwards in steps of $s$. In fact, for
$n+s<u$ the inequality $\tilde j_{n+s}\ge0$ reads
\[
 j_n\le j_{n+s}+j_{n-r}.
\]
Thus a step from $n+s$ to $n$ cannot increase the coefficient if
$j_{n-r}=0$. Start at $hr$. At each new index $n=hr-\ell s$ with
$\ell\ge1$, the index $n-r=(h-1)r-\ell s$ is negative if $h=1$ and
belongs to the preceding progression otherwise. Induction on $h$ gives
\[
 j_{hr-\ell s}=0\qquad(1\le h<k,\ \ell\ge0).
\]
\Needspace{12\baselineskip}
For $h=k$ the first step, from $u$ to $u-s$, is unavailable because
we need $n+s<u$. Starting instead at $u-s$, we can still descend in
steps of $s$ without increasing the coefficient. Thus
\[
 j_{u-m}=j_{(k-1)r-s}=0,\qquad j_{u-s}\ge j_{u-(k-1)s}=j_v .
\]
Now $\tilde c_u=c_{u-m}$ and $D_{u+s}\le-j_u$ by \eqref{lower}. The first
column of \eqref{four} gives
\[
 j_u+\lambda_k=j_{u-s}+c_{u-m}\ge j_v,\qquad j_u+j_v\lambda_k\le0 .
\]
If $j_v=1$, these inequalities give $1\le j_u+\lambda_k\le0$.
Thus $j_v=0$ and the second inequality gives $j_u=0$. The first now
gives $\lambda_k=j_{u-s}+c_{u-m}\ge1$ since $\lambda_k\ne0$.
For $k=2$ we would have $u-s=v$ and $u<m$, making both summands zero.
This proves \eqref{sign}.

\Needspace{18\baselineskip}
\medskip
\noindent\emph{Eliminating $\lambda_{k+1}$.}
In the second column of \eqref{four}, the multipliers of $\lambda_{k+1}$
are $-1$ and $j_w$. To cancel it, add $j_w$ times the upper entry to
the lower one. The other term in the upper entry contributes
$\lambda_k j_w(j_w-1)=0$. Using \eqref{sign} we obtain
\begin{equation}\label{last}
 D_{u+m}+j_w D_{u+r}=\lambda_k(k-1-\eps+j_{w+s})>j_{w+s}.
\end{equation}

We can bound the same expression from above using the two binary
polynomials. Since $j_u=0$, \eqref{lower} at $h=k+1$ gives
$D_{u+m}\le-\eps j_{u+r}\le0$. For the upper entry,
\[
 \tilde j_{u+r}=j_{u+r}+\eps(j_{u-s}-j_{u+r-s})\le j_{u+r}+\eps,\qquad
 \tilde c_{u+r}=1+\eps(c_{u-s}-1)\ge1-\eps
\]
by \eqref{ones}. Adding the bounds for the two entries gives
\[
 D_{u+m}+D_{u+r}\le (1-\eps)(j_{u+r}-1)+\eps\le\eps .
\]
Since $j_w$ is binary, \eqref{last} uses either the lower entry or the
column sum. Thus
\[
 D_{u+m}+j_wD_{u+r}
 =(1-j_w)D_{u+m}+j_w(D_{u+m}+D_{u+r})\le\eps j_w.
\]
Finally, $ks>m$ and $ks>u$ give $w+s=u+m-ks<\min\{u,m\}$.
Since $w+s<u$ we have $\tilde j_{w+s}\ge0$, and since $w+s<m$ this
says $j_{w+s}\ge\eps j_w$. Together with \eqref{last} this yields
\[
 j_{w+s}<D_{u+m}+j_w D_{u+r}\le\eps j_w\le j_{w+s}.\qedhere
\]
\end{proof}

\medskip
{\small\noindent\textit{Provenance.}
Alessandro Baravelli used \mbox{GPT-6.3 Astra} to develop the purely
algebraic proof presented here. An earlier proof using Fourier series
appears in \href{https://hexagonmath.org/2611.00674v2}{version~2}.\par}

\end{document}